\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Collapse without spontaneous radiation: the conditional wavefunction on one leaf, the Diósi--Penrose energy as two lifts, and the quantum Jeans scale on a closed universe},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Collapse without spontaneous radiation: the conditional
wavefunction on one leaf, the Diósi--Penrose energy as two lifts, and
the quantum Jeans scale on a closed universe}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
Gravity-related collapse models assign the Diósi--Penrose energy
\(E_G = \frac1{8\pi G}\int|\nabla(\Phi_A - \Phi_B)|^2\,dV\) a dynamical
role: it sets the decay rate of a superposition of distinct mass
distributions. In their spontaneous form, localising noise acts on all
matter at all times, heating charged particles and producing spontaneous
X-ray radiation; underground germanium experiments bound the required
smearing length at \(R_{\rm DP} > 2.54\) Å, excluding nuclear-scale
smearing.

In a base where space is flat Euclidean four-space and matter occupies
one advancing hypersurface (a leaf), with gravity induced by one field's
fluctuations and Lorentzian physics only through Osterwalder--Schrader
reconstruction, collapse takes a definite form. One leaf carries one
configuration of nodes and cannot split, because the degree of its Gauss
map is topological (\(W_3 = 2\pi^2\deg\nu\)). We show that no-signalling
forces the node reading: if the wavefunction's density \(|\psi|^2\)
gravitated and collapsed, a distant observer's field variance would
depend on the remote measurement basis by \(\tfrac14(F_L - F_R)^2\). The
particle is therefore the node, moving deterministically along the
phase-guided worldline bundle with equivariant crossing density
\(|\psi|^2\), and sourcing the leaf's gravitational lift configuration
by configuration. A measurement outcome is the conditional wavefunction
\(\psi_Y(x) = \Psi(x, Y)\) given the actual configuration \(Y\) of the
rest of the leaf. The branch-separation time
\(t_c = (w/\lambda)\sqrt{\ln(|c_-/c_+|/\epsilon)}\) is set solely by the
measuring interaction and contains no \(G\), no mass and no \(E_G\).
There is no fundamental collapse rate, no localising noise, no
spontaneous radiation and no smearing length needed: the framework
predicts a null result in underground collapse-radiation searches at
every sensitivity. The Diósi--Penrose energy \(E_G\) is the Dirichlet
cost of the difference of two lifts --- on the closed leaf, half the
Alexandrov--Fenchel Smarr deficit --- and governs branch-dependent
Newtonian entanglement phases rather than a decay rate, so the base
predicts positive gravitationally induced entanglement.

On the closed leaf the dipole (\(\ell = 1\)) is a diffeomorphism
(Obata), not a density mode. With the quantum pressure from the
node-to-density Jacobian and local gravity, a self-gravitating quantum
fluid has
\(\omega_\ell^2 = \hbar^2\lambda_\ell^2/4m^2a^4 - 4\pi G\rho_0\), and
the lowest physical mode, \(\ell = 2\), is stable if and only if
\(\rho_0 < 4\hbar^2/\pi Gm^2a^4\).
\end{abstract}

\emph{This paper: Zenodo DOI
\href{https://doi.org/10.5281/zenodo.25023874}{10.5281/zenodo.25023874},
with its verification scripts (tests 618, 655 and 3023) and run log.
Appendix V indexes every displayed result against the check that
verifies it and discloses the use of AI systems. The author's other work
is archived at concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

\textbf{What is known.} Diósi (1987, 1989) and Penrose (1996) proposed
that a spatial superposition of mass distributions decays at a rate set
by \(E_G/\hbar\). Dynamical collapse models are reviewed by Bassi et
al.~(2013). In the spontaneous Diósi--Penrose and GRW models, localising
noise kicks charged particles and implies spontaneous X-ray emission
from isolated matter. Underground germanium searches bound the
Diósi--Penrose smearing length, first at \(0.54\) Å (Donadi et al.~2021)
and then at \(R_{\rm DP} > (2.54 \pm 0.03)\) Å at 95\% CL (Majorana
Demonstrator, Arnquist et al.~2022, 2023), excluding nuclear-scale
smearing. In foundations of quantum mechanics, Gisin (1990) and
Polchinski (1991) showed that nonlinear state-dependent couplings
combined with collapse enable superluminal signalling; Dürr, Goldstein
and Zanghì

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1991}
\tightlist
\item
  formulated effective collapse in Bohmian mechanics through the
  conditional wavefunction given the actual configuration of the
  environment. Gravitationally induced entanglement between two
  superposed masses was proposed as a laboratory test of the quantum
  nature of the gravitational interaction (Bose et al.~2017; Marletto
  and Vedral 2017). For a self-gravitating quantum fluid (the
  Schrödinger--Poisson system), the quantum pressure introduces a Jeans
  scale (Hu, Barkana and Gruzinov 2000).
\end{enumerate}

\textbf{What is new.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The Diósi--Penrose energy \(E_G\) is the Dirichlet energy of the
  difference of two lifts of one leaf --- on a closed leaf, half the
  Alexandrov--Fenchel Smarr deficit {[}G1{]} --- and acts as a
  configuration-by-configuration gravitational phase cost, not a decay
  rate; every joint configuration sources its own lift, so the base
  predicts positive gravitationally induced entanglement (Section 2).
\item
  No-signalling forces the node reading (Theorem 3.1): what gravitates
  and what the one leaf carries is the actual configuration of nodes,
  not a gravitating bundle. Measurement is the conditional wavefunction
  given the rest of the leaf's configuration, with Born frequencies from
  deterministic equivariant nodes, no fundamental collapse rate, no
  localising noise, no spontaneous radiation and no smearing length
  needed (Propositions 3.2--3.5). This delivers a sharp prediction: a
  null result in underground collapse-radiation searches at every
  sensitivity.
\item
  The closed-leaf quantum Jeans relation, with the dipole as a
  restacking gauge and gravity entering locally (Section 4).
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-diuxf3sipenrose-energy-as-two-lifts}{%
\subsection{2. The Diósi--Penrose energy as two
lifts}\label{the-diuxf3sipenrose-energy-as-two-lifts}}

\textbf{Proposition 2.1.} \emph{For \(\delta\rho = \rho_A - \rho_B\),}
\[E_G = \frac1{8\pi G}\int|\nabla(\Phi_A - \Phi_B)|^2\,dV = \frac G2\iint\frac{\delta\rho(x)\,\delta\rho(y)}{|x - y|}\,dV_xdV_y = 2\pi G\int\frac{|\widehat{\delta\rho}(k)|^2}{k^2}\frac{d^3k}{(2\pi)^3}.\]
\emph{For two Gaussian blobs of mass \(m\) and standard deviation \(s\),
\(\rho(x) = m(2\pi s^2)^{-3/2}e^{-|x|^2/2s^2}\), displaced by \(d\),
\(E_G = Gm^2[1/\sqrt\pi\,s - \mathrm{erf}(d/2s)/d]\). (With
\(e^{-|x|^2/s^2}\) instead it is
\(\sqrt2/\sqrt\pi\,s - \mathrm{erf}(d/\sqrt2s)/d\).)} \emph{(test 618
P1)}

In the flat four-space base, the gravitational potential is the leaf's
normal lift \(\zeta\), and the clock rate follows it {[}W4{]}. On a
closed leaf of radius \(a\), the lift obeys the closed-slice Gauss law
\((-\Delta_{S^3} - 3)\zeta = 4\pi Ga^2\delta\rho\) (Bardeen 1980;
{[}S5{]}), with its \(\ell = 0\) part fixed by the background and its
\(\ell = 1\) part the restacking gauge of Proposition 4.1. Its Green
function is the inverse of \(-\Delta_{S^3} - 3\) on \(\ell \ge 2\),
which reduces to Newton's \(Gm/r\) near each node. On the closed leaf
the flat-space kernel \(1/|x - y|\) of Proposition 2.1 is replaced by
that Green function, and for laboratory distributions the difference is
suppressed by powers of their size over the leaf's radius.

On a closed convex leaf with support perturbation \(\Delta\zeta\)
solving the closed-slice Gauss law for \(\delta\rho = \rho_A - \rho_B\),
the first Alexandrov--Fenchel deficit \(W_2^2 - 3W_1W_3\) equals
\(6\pi^2 a^2\int\Delta\zeta(-\Delta_{S^3} - 3)\Delta\zeta\,d\nu\), and
Smarr's defect is
\(E - 2TS = (W_2^2 - 3W_1W_3)/4\pi GW_2 = \int_{S^3(a)}\Delta\zeta\,\delta\rho\,dV\)
{[}G1{]}. The closed-leaf Diósi--Penrose energy is therefore
\[E_G^{\rm closed}(\rho_A - \rho_B) = \tfrac12\int_{S^3(a)}\Delta\zeta\,\delta\rho\,dV = \tfrac12(E - 2TS)[\Delta\zeta] = (F - F_{\rm round})[\Delta\zeta],\]
which vanishes identically on the \(\ell = 1\) restacking shifts.
\emph{(test 3023 P7: the four forms agree to \(10^{-9}\) on a multipole
source with an added \(\ell = 1\) shift, against the exact spectral
value \(2\pi Ga^5\epsilon^2\sum_\ell\rho_\ell^2/(\ell - 1)(\ell + 3)\))}

\(E_G\) is the Dirichlet cost, in the leaf's own lift, of two mass
configurations being different. It is a cost, not a decay rate. Because
the leaf carries one actual configuration of nodes (Section 3), one leaf
never carries two dents at the same place. For two superposed masses
each held in two places on one leaf, every joint configuration sources
its own lift, so each branch pair accumulates its own Newtonian phase
\(\exp(-i\Phi_{ab}t/\hbar)\) and the masses entangle (Bose et al.~2017;
Marletto and Vedral 2017). A gravitating bundle \(|\psi|^2\), as in
Schrödinger--Newton, entangles nothing. The base therefore predicts
positive gravitationally induced entanglement, with no graviton pole
{[}W1, §6{]}. \emph{(test 3023 P8: concurrence \(|\sin(\Delta\phi/2)|\)
and entropy \(\ln 2\) at \(\Delta\phi = \pi\); C5, mean-field phases
leave a product state)}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-conditional-wavefunction-no-rate-no-noise-no-spontaneous-radiation}{%
\subsection{3. The conditional wavefunction: no rate, no noise, no
spontaneous
radiation}\label{the-conditional-wavefunction-no-rate-no-noise-no-spontaneous-radiation}}

In the base, the wavefunction \(\psi = \sqrt\rho\,e^{iS}\) combines the
worldline bundle's crossing density \(\rho = |\psi|^2\), the
Hamilton--Jacobi phase \(S\) guiding the trajectories
(\(\mathbf v = \nabla S/m\)), and Bohm's quantum potential
\(Q = -(\hbar^2/2m)\Delta\sqrt\rho/\sqrt\rho\) as the node-to-density
Jacobian in the Euclidean measure {[}Q1, S5{]}. The leaf itself is one
connected three-sphere throughout its history: its Gauss-map degree
\(W_3 = \int\sigma_3\,dV = 2\pi^2\deg\nu\) is topological {[}G1{]}, so
the leaf cannot split into branches: one leaf gives one outcome. The
wavefunction's branches are terms of \(\psi\); the leaf carries one
configuration of nodes, and its lift is that configuration's.

\textbf{Theorem 3.1 (the node reading is forced by no signalling).}
\emph{Let Alice and Bob share the entangled state
\((|\!\uparrow\rangle|L\rangle + |\!\downarrow\rangle|R\rangle)/\sqrt2\),
where Bob's mass sits at \(L\) or \(R\) and produces gravitational field
\(F_L\) or \(F_R\) at Bob's probe.}

\begin{itemize}
\tightlist
\item
  \emph{If the field is sourced configuration by configuration (the node
  reading), Bob's ensemble expectations
  \(\langle F\rangle = \tfrac12(F_L + F_R)\) and
  \(\langle F^2\rangle = \tfrac12(F_L^2 + F_R^2)\) are identical whether
  Alice measures in the \(Z\) basis or the \(X\) basis.}
\item
  \emph{If instead the bundle's density \(|\psi|^2\) gravitates and
  collapses upon Alice's measurement, then under an \(X\)-basis
  measurement Bob's collapsed state is
  \((|L\rangle \pm |R\rangle)/\sqrt2\) with mean field
  \(\tfrac12(F_L + F_R)\) in every run, so
  \(\langle F^2\rangle_X = \tfrac14(F_L + F_R)^2\), differing from the
  \(Z\)-basis variance by}
  \[\langle F^2\rangle_Z - \langle F^2\rangle_X = \tfrac14(F_L - F_R)^2 > 0,\]
  \emph{which allows superluminal signalling (Gisin 1990; Polchinski
  1991).}
\end{itemize}

\emph{Therefore what gravitates, and what the one leaf carries, is the
actual configuration: the particle is the node, and the bundle is the
wavefunction that guides it.} \emph{(test 655 P1, C1; test 3023 P3, C2b:
the gravitational Bell test on the full three-party state)}

\textbf{Proposition 3.2 (Born's frequencies from deterministic nodes).}
\emph{With nodes distributed by the measure \(|\psi_0|^2\) and moved
deterministically along the guidance velocity
\(v = (\hbar/m)\,\mathrm{Im}(\psi'/\psi)\) with no randomness,
continuity keeps the distribution equal to \(|\psi(t)|^2\) at every time
(equivariance). Nodes cannot cross, and in a superposition of separating
wavepackets \(c_+\phi_+ + c_-\phi_-\) they arrive in each outgoing
packet with its exact Born weight \(|c_\pm|^2\). An initial distribution
other than \(|\psi_0|^2\) misses \(|c_\pm|^2\).} \emph{(test 655 P2, C2:
4000 nodes with \(|c_+|^2 = 0.3\) integrated with DOP853; exact order
preservation, Born fraction within \(3\sigma\), uniform control fails by
\(> 5\sigma\))}

The randomness of an outcome is where the node sits under the Euclidean
measure the framework is built from, not a stochastic term added to the
dynamics.

\textbf{Proposition 3.3 (effective collapse is the conditional
wavefunction).} \emph{Couple the system (\(s = \pm 1\) on branches
\(\phi_\pm\)) to a pointer \(y\) via \(H = \lambda s\,p_y\), giving
\(\Psi(x, y, t) = c_+\phi_+(x)\chi(y - \lambda t) + c_-\phi_-(x)\chi(y + \lambda t)\)
with \(\chi\) Gaussian of width \(w\). Given the actual pointer node
\(Y\) on the one leaf, the measured system's state is the conditional
wavefunction}
\[\psi_Y(x) = \Psi(x, Y) = c_+\chi(Y - \lambda t)\,\phi_+(x) + c_-\chi(Y + \lambda t)\,\phi_-(x)\]
\emph{(Dürr, Goldstein and Zanghì 1992). Once the pointer packets
separate (\(\lambda t \gg w\)), the empty branch's amplitude at \(Y\)
falls as a Gaussian in the pointer separation, leaving
\(\psi_Y(x) \propto \phi_+(x)\) or \(\phi_-(x)\) with Born weights
\(|c_\pm|^2\). At \(\lambda = 0\) both branches keep their weights at
every \(Y\).} \emph{(test 655 P3, C3: 4000 pointer nodes at
\(\lambda t = 8w\); empty-branch amplitude \(< 10^{-6}\) for every node
beyond \(2w\) from the midpoint, occupied fraction matching
\(|c_+|^2 = 0.3\))}

The electric or magnetic coupling of the measuring interaction
correlates the nodes of the apparatus and its environment with the
system, producing the disjoint supports in configuration space that
separate the branches. The leaf's own geometry is not the bath: the
gravitational lift follows its source instantaneously as a constraint
and carries no degrees of freedom away.

\textbf{Proposition 3.4 (no fundamental collapse rate).} \emph{For a
pointer node at the occupied branch's centre, the time for the empty
branch's relative amplitude to fall below \(\epsilon\) is}
\[t_c = \frac{w}{\lambda}\sqrt{\ln\left(\frac{|c_-/c_+|}{\epsilon}\right)}.\]
\emph{It scales as \(1/\lambda\) and contains no \(G\), no particle mass
\(m\) and no Diósi--Penrose energy \(E_G\). On the Euclidean stage there
is no rate at all, because time exists only after the
Osterwalder--Schrader reconstruction {[}W4{]}.} \emph{(test 655 P4:
exact scaling \(1, \tfrac12, \tfrac14\) for \(\lambda = 1, 2, 4\);
\(t_c\) unchanged when \(m \to 10m\) and \(E_G \to 100 E_G\), whereas
\(\hbar/E_G\) scales by \(1/100\))}

\textbf{Proposition 3.5 (no localising noise, no spontaneous radiation,
no smearing length).} \emph{A localising noise map of the Diósi--Penrose
or GRW form, multiplying the density matrix by
\(\exp(-(x - x')^2/4r^2)\) at rate \(L\), raises the momentum variance
at rate}
\[\frac{d\langle p^2\rangle}{dt} = \frac{\hbar^2 L}{2r^2}, \qquad \frac{d\langle H\rangle}{dt} = \frac{\hbar^2 L}{4mr^2},\]
\emph{supplying the kicks that make charged particles emit spontaneous
X-rays in underground detectors (Donadi et al.~2021; Arnquist et
al.~2022, 2023). The leaf's dynamics is the unitary Schrödinger
evolution of the universal wavefunction with deterministic nodes and no
noise term: \(\langle H\rangle\) and \(\langle p^2\rangle\) are
conserved, and a real stationary state's nodes satisfy \(v = 0\)
identically.} \emph{(test 655 P5, C4: exact symbolic heating rate;
unitary evolution conserves \(\langle H\rangle\) and
\(\langle p^2\rangle\) to \(10^{-12}\) over 200 steps; real
stationary-state velocity \(v = 0\))}

The underground bounds then stand as follows:

\begin{itemize}
\tightlist
\item
  The Majorana Demonstrator bound \(R_{\rm DP} > (2.54 \pm 0.03)\) Å at
  95\% CL (Arnquist et al.~2022, 2023) constrains models with a
  spontaneous noise term, and excludes Penrose's rate with nuclear-scale
  smearing (a germanium nucleus's zero-point spread is about \(0.06\) Å,
  and even a phonon-scale length \(k_D^{-1}\) to
  \(\pi/k_D \approx 0.72\)--\(2.27\) Å sits below \(2.54\) Å).
\item
  The leaf's dynamics has no noise term, so an isolated crystal in its
  bound states emits nothing spontaneously. No smearing length is
  needed; the lift resolves a point mass down to the wall at
  \(\Lambda\).
\item
  \textbf{Prediction.} Spontaneous collapse radiation is strictly zero,
  so underground experiments observe a null result at every sensitivity.
  A confirmed detection of spontaneous collapse radiation at any rate
  would falsify the leaf's dynamics.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-quantum-jeans-scale-on-a-closed-leaf}{%
\subsection{4. The quantum Jeans scale on a closed
leaf}\label{the-quantum-jeans-scale-on-a-closed-leaf}}

\textbf{Proposition 4.1 (the dipole is gauge).} \emph{On the unit
\(S^3\) the degree-one harmonic \(Y = \cos\chi\) satisfies
\(\mathrm{Hess}\,Y = -Y\gamma\) (Obata 1962). So a degree-one dent is a
diffeomorphism, the restacking of the leaf, not a physical density
mode.} \emph{(test 618 P2)}

\textbf{Proposition 4.2 (the Jeans relation).} \emph{Take a
self-gravitating quantum fluid of particle mass \(m\) on a fixed round
leaf of radius \(a\), on times short against the expansion, and
linearise its Madelung form: the continuity equation, the quantum Euler
equation and local gravitational focusing,
\(\nabla\cdot\partial_t\mathbf v\vert_{\rm grav} = -4\pi G\,\delta\rho\)
(Raychaudhuri's \(R_{00} = 4\pi G\,\delta\rho\) for pressureless matter,
in which the slice's curvature does not appear). The quantum potential
of a degree-\(\ell\) density mode is
\(\delta Q = \hbar^2\lambda_\ell\,\delta\rho/4m\rho_0a^2\) {[}Q1{]}.
Gravity enters locally, as in the closed-FRW growth equation
\(\Delta'' + \mathcal H\Delta' - 4\pi Ga^2\rho\Delta = 0\), which
carries no \(\lambda\) and no curvature (Bardeen 1980). Then}
\[\omega_\ell^2 = \frac{\hbar^2\lambda_\ell^2}{4m^2a^4} - 4\pi G\rho_0,\]
\emph{and the lowest physical mode, \(\ell = 2\) (\(\lambda = 8\)), is
stable if and only if \(\rho_0 < 4\hbar^2/\pi Gm^2a^4\).} \emph{(test
618 P3)}

A gravity term driven by the closed-slice potential alone would carry
\(\lambda/(\lambda - 3)\). That is \(8/5\) at \(\ell = 2\) \emph{(test
618 P4)}, and it is absent because growth is local. The scale matters
only for a field whose Jeans length reaches the leaf's curvature radius.
This is the Schrödinger--Poisson Jeans result on \(S^3\), on times short
against the expansion; it is not a relativistic threshold for the whole
cosmological history. The base's contribution is the join: the quantum
pressure is the collective-field Jacobian {[}Q1, S5{]}, and the gravity
is the induced general relativity {[}W1{]}.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{summary}{%
\subsection{5. Summary}\label{summary}}

In the flat four-space base, the leaf is one connected three-sphere with
topological Gauss-map degree \(W_3 = 2\pi^2\), so it cannot split and
carries one actual configuration of nodes. No-signalling forces the node
reading: the particle is the node, sourcing the gravitational lift
configuration by configuration and moving deterministically under the
phase-guided wavefunction with equivariant density \(|\psi|^2\). A
measurement outcome is the conditional wavefunction
\(\psi_Y(x) = \Psi(x, Y)\) given the actual configuration \(Y\) of the
rest of the leaf. The branch-separation time is set solely by the
measuring interaction and holds no \(G\), no mass and no \(E_G\). There
is no fundamental collapse rate, no localising noise, no spontaneous
radiation and no smearing length needed: the framework predicts a null
result in underground searches at every sensitivity. The Diósi--Penrose
energy \(E_G\) is the Dirichlet energy of the difference of two lifts
--- on the closed leaf, half the Alexandrov--Fenchel Smarr deficit ---
and governs configuration-by-configuration Newtonian entanglement phases
rather than a decay rate. On a closed leaf the dipole is gauge, and the
quantum Jeans relation with local gravity sets the stability of the
lowest physical mode.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification-index-and-disclosure}{%
\subsection{Appendix V. Verification index and
disclosure}\label{appendix-v.-verification-index-and-disclosure}}

\textbf{Scripts.} \texttt{test\_618\_collapse\_closed\_leaf.py} (Python
3, sympy, numpy, scipy), 4 checks;
\texttt{test\_655\_the\_conditional\_wavefunction.py} (Python 3, sympy,
numpy, scipy), 9 checks; and
\texttt{test\_3023\_ext10\_multinode\_bell\_decoherence.py} (Python 3
standard library), 23 checks; all pass (36 checks total). Each script's
docstring registers its checks before the run. The run log is
\texttt{RUN\_LOG.txt}.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
check
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Proposition 2.1 & \texttt{test\_618} P1 \\
Closed-leaf \(E_G\) as half the Smarr deficit & \texttt{test\_3023}
P5--P7, C4; {[}G1{]} Theorem 4.1; closed-slice Gauss law cited (Bardeen
1980, {[}S5{]}) \\
Positive gravitationally induced entanglement & \texttt{test\_3023} P8,
C5; Bose et al.~2017, Marletto and Vedral 2017 cited \\
Theorem 3.1 (node reading forced by no signalling) & \texttt{test\_655}
P1, C1; \texttt{test\_3023} P3, C2b; Gisin 1990 and Polchinski 1991
cited \\
Proposition 3.2 (Born frequencies from deterministic nodes) &
\texttt{test\_655} P2, C2 \\
Proposition 3.3 (effective collapse = conditional wavefunction) &
\texttt{test\_655} P3, C3; Dürr, Goldstein and Zanghì 1992 cited \\
Proposition 3.4 (no fundamental collapse rate) & \texttt{test\_655}
P4 \\
Proposition 3.5 (no noise, no spontaneous radiation, underground bound)
& \texttt{test\_655} P5, C4; Donadi et al.~2021, Arnquist et al.~2022,
2023 cited \\
Proposition 4.1 (dipole is gauge) & \texttt{test\_618} P2 \\
Proposition 4.2 (closed-leaf quantum Jeans relation) &
\texttt{test\_618} P3, P4 \\
\end{longtable}

\textbf{Disclosure.} Large-language-model systems (Anthropic's Claude)
were used, under the author's direction, to derive and check results,
search the literature, draft the paper and write and run the
verification scripts. One script (\texttt{test\_3023}) was written by
Gemini (Google) and checked against the derivation. Every claim is gated
by a script here or is a cited result. All errors remain the author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

\begin{itemize}
\tightlist
\item
  I. J. Arnquist et al.~(Majorana Collaboration), \emph{Search for
  spontaneous radiation from wave function collapse in the Majorana
  Demonstrator}, Phys. Rev.~Lett. 129 (2022) 080401, arXiv:2202.01343;
  Erratum, Phys. Rev.~Lett. 130 (2023)

  \begin{enumerate}
  \def\labelenumi{\arabic{enumi}.}
  \setcounter{enumi}{239901}
  \tightlist
  \item
  \end{enumerate}
\item
  J. M. Bardeen, \emph{Gauge-invariant cosmological perturbations},
  Phys. Rev.~D 22 (1980) 1882--1905.
\item
  A. Bassi, K. Lochan, S. Satin, T. P. Singh and H. Ulbricht,
  \emph{Models of wave-function collapse, underlying theories, and
  experimental tests}, Rev.~Mod. Phys. 85 (2013) 471--527.
\item
  S. Bose et al., \emph{Spin entanglement witness for quantum gravity},
  Phys. Rev.~Lett. 119 (2017) 240401, arXiv:1707.06050.
\item
  L. Diósi, \emph{A universal master equation for the gravitational
  violation of quantum mechanics}, Phys. Lett. A 120

  \begin{enumerate}
  \def\labelenumi{(\arabic{enumi})}
  \setcounter{enumi}{1986}
  \tightlist
  \item
    377--381; \emph{Models for universal reduction of macroscopic
    quantum fluctuations}, Phys. Rev.~A 40 (1989) 1165--1174.
  \end{enumerate}
\item
  S. Donadi et al., \emph{Underground test of gravity-related wave
  function collapse}, Nature Phys. 17 (2021) 74--78.
\item
  D. Dürr, S. Goldstein and N. Zanghì, \emph{Quantum equilibrium and the
  origin of absolute uncertainty}, J. Stat. Phys. 67

  \begin{enumerate}
  \def\labelenumi{(\arabic{enumi})}
  \setcounter{enumi}{1991}
  \tightlist
  \item
    843--907.
  \end{enumerate}
\item
  N. Gisin, \emph{Weinberg's non-linear quantum mechanics and
  supraluminal communications}, Phys. Lett. A 143 (1990) 1--2.
\item
  W. Hu, R. Barkana and A. Gruzinov, \emph{Cold and fuzzy dark matter},
  Phys. Rev.~Lett. 85 (2000) 1158--1161.
\item
  C. Marletto and V. Vedral, \emph{Gravitationally induced entanglement
  between two massive particles is sufficient evidence of quantum
  effects in gravity}, Phys. Rev.~Lett. 119 (2017) 240402,
  arXiv:1707.06036.
\item
  M. Obata, \emph{Certain conditions for a Riemannian manifold to be
  isometric with a sphere}, J. Math. Soc. Japan 14 (1962) 333--340.
\item
  R. Penrose, \emph{On gravity's role in quantum state reduction},
  Gen.~Rel. Grav. 28 (1996) 581--600.
\item
  J. Polchinski, \emph{Weinberg's nonlinear quantum mechanics and the
  Einstein--Podolsky--Rosen paradox}, Phys. Rev.~Lett. 66

  \begin{enumerate}
  \def\labelenumi{(\arabic{enumi})}
  \setcounter{enumi}{1990}
  \tightlist
  \item
    397--400.
  \end{enumerate}
\end{itemize}

\textbf{Companion papers.} By the same author (2026), deposited at
Zenodo:

\begin{itemize}
\tightlist
\item
  {[}G1{]} \emph{Thermodynamics of a convex hypersurface in flat
  four-space: Steiner's chain as a first law, and Smarr's relation as
  the Alexandrov--Fenchel equality}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322813}{10.5281/zenodo.24322813}.
\item
  {[}Q1{]} \emph{Bohm's quantum potential on an embedded hypersurface:
  one Jacobian, three consequences, and why a fold is not a node}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322829}{10.5281/zenodo.24322829}.
\item
  {[}S5{]} \emph{Nodes, density and potential on a closed three-sphere:
  the Poisson equation of a closed universe as a collective field}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322827}{10.5281/zenodo.24322827}.
\item
  {[}W1{]} \emph{Induced gravity from one field and one wall: Newton's
  constant, the tension and the least stiffness on a stack of round
  three-spheres}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322831}{10.5281/zenodo.24322831}.
\item
  {[}W4{]} \emph{Time from reconstruction: a timeless flat four-space,
  one advancing hypersurface, and the Lorentzian world it reconstructs}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322833}{10.5281/zenodo.24322833}.
\end{itemize}

\end{document}